\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\newcommand{\pc}{\phi_{\overline{aba}}}
\newcommand{\pa}{\phi_{aba}}
\newcommand{\rev}{\operatorname{rev}}
\newcommand{\Cat}{\operatorname{Cat}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\begin{document}
\title{Two conjectures of Ganesh, Xia and Ying\\ on stack-sorting for set partitions}
\hypersetup{pdftitle={Two conjectures of Ganesh, Xia and Ying on stack-sorting for set partitions},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 27 December 2026}
\maketitle
\begin{abstract}
Ganesh, Xia and Ying studied two stack-sorting maps on set partitions, in which the stack avoids the pattern $aba$ either as a consecutive pattern or as a classical pattern. They conjectured that the maximum number of preimages of a set partition of length $n$ under the first map is given by the generating function $2x/(1-2x+\sqrt{1-4x^3})$, and that the set partition $a_1a_2^2\cdots a_n^n$ has the most preimages of all set partitions of length $n(n+1)/2$ under the second map. We show that both conjectures are false. The conjectured value in the first conjecture is an upper bound for all $n$, and it is attained if and only if $n \le 11$. In the second conjecture we give, for every $n \ge 5$, a set partition of length $n(n+1)/2$ with more preimages. All theorems are formalized in Lean~4.
\end{abstract}

\section{Introduction}
A \emph{word} is a finite sequence of letters. Two words are equivalent if one is obtained from the other by an injective renaming of the letters. The equivalence classes of words of length $n$ correspond to the set partitions of $\{1,\dots,n\}$. A word is \emph{sorted} if all occurrences of each letter are consecutive.

Xia~\cite{xia} defined deterministic stack-sorting maps on set partitions, after the work of Defant and Kravitz~\cite{dk}. The letters of a word are pushed onto a stack from left to right. If a push would create a forbidden pattern in the stack, then letters are popped to the output until the push is allowed. At the end the stack is emptied. For the map $\pa$ the forbidden pattern is $x \cdots y \cdots x$ with $y \ne x$, and for the map $\pc$ it is $xyx$ with $y \ne x$ in three consecutive positions of the stack. Both maps respect equivalence.

Ganesh, Xia and Ying~\cite{gxy} proved that the maximum number of preimages of a set partition of length $n$ grows at least exponentially for both maps. They stated three conjectures~\cite[Section~6]{gxy}. The first two are:
\begin{quote}
\textbf{Conjecture 6.1.} The maximum number of preimages under $\pc$ that a set partition of length $n$ can have is given by $\dfrac{2x}{1-2x+\sqrt{1-4x^3}}$.

\textbf{Conjecture 6.2.} The set partition of length $\frac{n(n+1)}{2}$ with the most number of preimages under $\pa$ is given by $a_1^1a_2^2\cdots a_n^n$.
\end{quote}
Let $F(x) = 2x/(1-2x+\sqrt{1-4x^3})$ and let $M(n)$ be the maximum in Conjecture~6.1. The paper does not say which coefficient of $F$ belongs to the length $n$. We have $F(x) = x+x^2+x^3+2x^4+3x^5+4x^6+7x^7+\cdots$ and $M(1),\dots,M(6) = 1,1,2,3,4,7$, so the only reading that agrees with small cases is $M(n) = [x^{n+1}]F(x)$.

\begin{theorem}\label{thm:cons}
For every $n \ge 1$ we have $M(n) \le [x^{n+1}]F(x)$, with equality if and only if $n \le 11$.
\end{theorem}

In particular, Conjecture~6.1 is false. The first counterexample is $M(12) = 107$, where the conjecture predicts~$108$.

\begin{corollary}\label{cor:fib}
For every $n \ge 1$ the number $M(n)$ is at most the $n$-th Fibonacci number.
\end{corollary}

\begin{theorem}\label{thm:aba}
Let $n \ge 5$. Under $\pa$ the word
\[
a_1\,a_2^2\,a_3^2\,a_4^3\,a_5^3\,a_6^4\;a_7^6\,a_8^7\cdots a_{n+1}^{n}
\]
of length $n(n+1)/2$ has more preimages than $a_1a_2^2\cdots a_n^n$.
\end{theorem}

For $n = 5$ the part after $a_6^4$ is empty, and the numbers of preimages are $13838$ and $13068$. So Conjecture~6.2 is false for every $n \ge 5$. For $n \le 4$ it is true by an exhaustive computation; the maxima are $1$, $2$, $13$ and $250$.

The third conjecture~\cite[Conjecture~6.3]{gxy} says that the image of $\pc$ has at most $2B(n-1)$ elements of length $n$, where $B(n)$ is the $n$-th Bell number. We do not know a proof. We checked it by computer for $n \le 13$.

\section{The consecutive map}
Let $q$ be a word of length $n$. The number of preimages of the class of $q$ under $\pc$ is equal to the number of words $p$ with $\pc(p) = q$: the word $\pc(p)$ is a rearrangement of $p$, so every preimage of the class has exactly one representative $p$ with $\pc(p) = q$. We write $\operatorname{fert}(q)$ for this number.

Let $p$ be a word. If $p$ has a factor $xyx$ with $y \ne x$, take the first such factor and delete its middle letter~$y$. Repeat this as long as possible. Let $\eta$ be the word of the deleted letters in the order of their deletion, and let $r$ be the remaining word. Then $\pc(p) = \eta\,\rev(r)$ by~\cite[Lemma~2.3]{gxy}. We write $\sigma(p) = (\eta,r)$ and
\[
K(\eta,r) = |\{p : \sigma(p) = (\eta,r)\}|.
\]
If $t = |\eta|$ is given, then $\eta$ and $r$ are determined by $q = \eta\,\rev(r)$. For $q = q_1\cdots q_n$ this gives
\begin{equation}\label{eq:fert}
\operatorname{fert}(q) = \sum_{t=0}^{n-1} N_t(q), \qquad N_t(q) = K(q_1\cdots q_t,\ q_nq_{n-1}\cdots q_{t+1}).
\end{equation}
The term $t = n$ does not occur, because $r$ is not empty. For a word $r$ let $e(r)$ be the number of pairs of equal neighbours in $r$.

\begin{lemma}\label{lem:K}
Let $\eta$ be a word of length $t$ and let $r$ be a word.
\begin{enumerate}
\item[(a)] $K(\eta,r) \le \binom{e(r)}{t}$.
\item[(b)] If $r = z^m$ and $\eta$ ends with $z$, then $K(\eta,r) = 0$.
\item[(c)] If $r$ ends with $cc$ and $\eta$ ends with $c$, then $K(\eta,r) \le \binom{e(r)-1}{t}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $p$ be a nonempty word with first letter $x$. If $p = xyxu$ with $y \ne x$, then $y$ is deleted first. Let $\sigma(xu) = (\eta',r')$. The word $r'$ begins with $x$, and $\sigma(p) = (y\eta',xr')$, since no factor $xyx$ with $y \ne x$ can begin at the first letter of a word $xx\cdots$. In all other cases write $p = xu$ and $\sigma(u) = (\eta,r')$. A deletion in $u$ replaces a factor $zyz$ by $zz$, so the second letter of $u$ either does not change or becomes equal to the first letter of $u$. Hence the first letter of $u$ is never deleted between two letters $x$, and $\sigma(p) = (\eta,xr')$. This proves
\begin{equation}\label{eq:rec}
K(\eta,xr') \le K(\eta,r')+\delta\,K(\eta',r'),
\end{equation}
where $\delta = 1$ if $r'$ begins with $x$ and $\eta = y\eta'$ with $y \ne x$, and $\delta = 0$ otherwise. In the case $\delta = 0$ the second term is omitted. All three parts follow from~\eqref{eq:rec} by induction on $|r|$.

(a) We have $K(\eta,\emptyset) \le \binom{0}{t}$. If $r'$ begins with $x$, then $e(xr') = e(r')+1$, and the claim follows from Pascal's rule. Otherwise $e(xr') = e(r')$ and $\delta = 0$.

(b) For $m = 0$ this is clear. For $m \ge 1$ the first term of~\eqref{eq:rec} is zero by induction. If $\delta = 1$, then $\eta = y\eta'$ with $y \ne z$, so $\eta'$ is not empty and ends with $z$, and the second term is zero, too.

(c) For $r = cc$ this is part~(b). Let $r = xr'$, where $r'$ ends with $cc$. If $\delta = 0$ or $\eta'$ is not empty, then the claim follows from the induction hypothesis as in~(a). If $\delta = 1$ and $\eta'$ is empty, then $t = 1$ and $K(\eta',r') \le 1$ by~(a), so $K(\eta,r) \le (e(r')-1)+1 = e(r)-1$.
\end{proof}

For $0 \le s < n$ let
\[
B_s(n) = \sum_{t=0}^{s-1}\binom{n-2-t}{t}+\binom{n-1-s}{s}.
\]

\begin{lemma}\label{lem:B}
Let $q$ be a word of length $n \ge 1$ and write $q = q'z^{n-s}$, where $s < n$ and $q'$ is a word of length $s$ that does not end with $z$. Then $\operatorname{fert}(q) \le B_s(n)$. If $s \ge 4$ and $n \ge 6$, then $\operatorname{fert}(q) < B_s(n)$.
\end{lemma}
\begin{proof}
We use~\eqref{eq:fert}. Let $r = q_n\cdots q_{t+1}$. If $t > s$, then $r$ is a power of $z$ and $q_1\cdots q_t$ ends with $z$, so $N_t(q) = 0$ by Lemma~\ref{lem:K}(b). If $t = s$, then $e(r) = n-1-s$. If $t < s$, then $r$ contains the letter $z$ and the letter $q_s \ne z$, so $e(r) \le |r|-2 = n-2-t$. The first claim now follows from Lemma~\ref{lem:K}(a).

Let $s \ge 4$ and $n \ge 6$. The word $q_4\cdots q_n$ contains $q_s$ and $z$, so it has at most $n-5$ pairs of equal neighbours. We show that $N_1(q) < \binom{n-3}{1}$ or $N_2(q) < \binom{n-4}{2}$. If $q_2 \ne q_3$, then $q_2\cdots q_n$ has at most $n-4$ such pairs, so $N_1(q) \le n-4$. If $q_3 \ne q_4$, then $q_3\cdots q_n$ has at most $n-5$ such pairs, so $N_2(q) \le \binom{n-5}{2} < \binom{n-4}{2}$. If $q_2 = q_3 = q_4 = c$, then $q_1q_2$ ends with $c$ and $q_n\cdots q_3$ ends with $cc$ and has at most $n-4$ such pairs, so $N_2(q) \le \binom{n-5}{2}$ by Lemma~\ref{lem:K}(c).
\end{proof}

\begin{lemma}\label{lem:max}
Let $n \ge 1$ and $a_n = B_{\lfloor n/3\rfloor}(n)$. Then $B_s(n) \le a_n$ for all $s < n$. If $n \ge 12$ and $s \le 3$, then $B_s(n) < a_n$.
\end{lemma}
\begin{proof}
We have $B_1(n)-B_0(n) = n-2 \ge 0$ for $n \ge 2$. For $1 \le s < n-1$ let $N = n-s-2$. Pascal's rule gives
\[
B_{s+1}(n)-B_s(n) = \binom{N}{s}+\binom{N}{s+1}-\binom{N+1}{s} = \binom{N}{s+1}-\binom{N}{s-1}.
\]
This is nonnegative if $2s \le N$, that is, if $3s \le n-2$, and it is at most zero if $3s \ge n-2$. So $B_s(n)$ is weakly increasing in $s$ for $s \le \lfloor n/3\rfloor$ and weakly decreasing from there on. (For $n = 2$ we have $B_0(2) = B_1(2) = 1$.) If $n \ge 12$, then $B_0(n) \le \cdots \le B_3(n)$, and $B_4(n)-B_3(n) = \binom{n-5}{4}-\binom{n-5}{2} > 0$ because $(n-7)(n-8) \geq 20 > 12$.
\end{proof}

\begin{lemma}\label{lem:gf}
For all $n \ge 1$ we have $a_n = [x^{n+1}]F(x)$.
\end{lemma}
\begin{proof}
Put $a_0 = 1$, and let $\Cat_m$ be the $m$-th Catalan number. We first show for $n \ge 0$ that
\begin{equation}\label{eq:arec}
a_{n+2} = a_{n+1}+a_n-\begin{cases}\Cat_{n/3} & \text{if } 3 \mid n,\\ 0 & \text{otherwise.}\end{cases}
\end{equation}
Pascal's rule, applied to each term, gives $B_{s+1}(n+2) = B_{s+1}(n+1)+B_s(n)$ for $s < n$. By the proof of Lemma~\ref{lem:max}, $B_m(3m+2) = B_{m+1}(3m+2) = a_{3m+2}$. For $n = 3m+1$ and $n = 3m+2$ the identity with $s = m$ is therefore~\eqref{eq:arec}. For $n = 3m$ with $m \ge 2$ the identity with $s = m-1$ gives $a_{3m+2} = a_{3m+1}+B_{m-1}(3m)$, and
\[
a_{3m}-B_{m-1}(3m) = \binom{2m-1}{m}-\binom{2m-1}{m-2} = \Cat_m.
\]
The cases $m \le 1$ are checked directly.

Let $A(x) = \sum_{n\ge0} a_nx^n$, let $C(x)$ be the generating function of the Catalan numbers, and let $T = C(x^3)$. Then~\eqref{eq:arec} and $a_0 = a_1 = 1$ give $(1-x-x^2)A = 1-x^2T$. From $T = 1+x^3T^2$ we get $(1-x^2T)(1-x-x^3T) = 1-x-x^2$. Hence $A = 1/(1-x-x^3T)$. Since $\sqrt{1-4x^3} = 1-2x^3T$, this means $xA = F$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cons}]
Lemmas~\ref{lem:B}, \ref{lem:max} and~\ref{lem:gf} give $M(n) \le a_n = [x^{n+1}]F(x)$ for all $n \ge 1$. Let $n \ge 12$ and let $q$ be a word of length $n$. If $s \ge 4$, then $\operatorname{fert}(q) < B_s(n) \le a_n$. If $s \le 3$, then $\operatorname{fert}(q) \le B_s(n) < a_n$. So $M(n) < a_n$. For $n \le 11$ the following words have $a_n$ preimages.
\[
\begin{array}{c|ccccccccccc}
n & 1&2&3&4&5&6&7&8&9&10&11\\\hline
q & a & a^2 & ab^2 & ab^3 & ab^4 & a^2b^4 & a^2b^5 & a^2b^6 & ab^2c^6 & ab^2c^7 & ab^2c^8\\
a_n & 1&1&2&3&4&7&11&16&27&43&65
\end{array}
\]
The numbers of preimages were computed from~\eqref{eq:fert} and are verified by the kernel of Lean.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:fib}]
We have $a_1 = a_2 = 1$ and $a_{n+2} \le a_{n+1}+a_n$ by~\eqref{eq:arec}.
\end{proof}

\begin{remark}
An exhaustive computation gives $M(12) = 107$ and $M(13) = 172$, while $a_{12} = 108$ and $a_{13} = 173$. The value $107$ is attained, for example, by $a^2b^2c^8$. We do not know a formula for $M(n)$ for larger $n$.
\end{remark}

\section{The classical map}
Let $f(q)$ be the number of words $p$ with $\pa(p) = q$. As before, $f(q)$ is the number of preimages of the class of $q$. We have $f(\emptyset) = 1$. For $k \ge 0$ and a word $w$ let
\[
g_k(w) = \sum_{w = u_1u_2\cdots u_k} f(u_1)f(u_2)\cdots f(u_k),
\]
where the factors $u_i$ may be empty.

\begin{lemma}\label{lem:rec}
If the letter $x$ does not occur in $w$ and $k \ge 1$, then $f(wx^k) = g_k(w)$.
\end{lemma}
\begin{proof}
If $s_1,\dots,s_k$ do not contain $x$, then
\begin{equation}\label{eq:xia}
\pa(xs_1xs_2\cdots xs_k) = \pa(s_1)\pa(s_2)\cdots\pa(s_k)x^k
\end{equation}
by~\cite[Lemma~3.1]{xia}. (If some of the $s_i$ are empty, then the neighbouring letters $x$ form a longer run, and the formula remains true because $\pa(\emptyset) = \emptyset$.) The last letter of $\pa(p)$ is the first letter of $p$. So a word $p$ with $\pa(p) = wx^k$ begins with $x$. It contains $x$ exactly $k$ times and has the form in~\eqref{eq:xia} with $\pa(s_1)\cdots\pa(s_k) = w$. The numbers of choices for the $s_i$ multiply.
\end{proof}

\begin{lemma}\label{lem:lin}
Let $c$ be a sorted word. There are nonnegative integers $c_1,c_2,\dots$, almost all zero but not all zero, such that
\[
f(wc) = \sum_{j \ge 1} c_j\,g_j(w)
\]
for all words $w$ that have no letter in common with $c$.
\end{lemma}
\begin{proof}
We show by induction on $|c|$ that for every $k \ge 1$ the function $w \mapsto g_k(wc)$ is a combination of $g_1,g_2,\dots$ with nonnegative integer coefficients. For $c = \emptyset$ this is clear. Let $c = c'x^i$, where $i \ge 1$ and $x$ does not occur in $c'$. By Lemma~\ref{lem:rec}, $g_1(wc) = f(wc) = g_i(wc')$, and the claim for $k = 1$ follows by induction. For $k \ge 1$ we distinguish whether the first factor of $wc$ ends in $w$ or not:
\[
g_{k+1}(wc) = \sum_{w = uv} f(u)\,g_k(vc)+\sum_{c = c_1c_2,\ c_1\neq\emptyset} f(wc_1)\,g_k(c_2).
\]
By induction on $k$ we have $g_k(vc) = \sum_j b_jg_j(v)$ with $b_j \ge 0$, so the first sum is $\sum_j b_jg_{j+1}(w)$. The prefixes $c_1$ of $c$ are sorted, and the claim for $f(wc_1) = g_1(wc_1)$ is already known: for $c_1 \ne c$ by the induction hypothesis on $|c|$, and for $c_1 = c$ by the case $k = 1$. This proves the claim. The coefficients for $f(wc)$ are not all zero, since $f(c) \ge 1$: a sorted word $c$ satisfies $\pa(\rev(c)) = c$ by~\eqref{eq:xia}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:aba}]
Let
\[
A = a_1a_2^2a_3^3a_4^4a_5^5, \qquad B = a_1a_2^2a_3^2a_4^3a_5^3a_6^4, \qquad c = a_7^6a_8^7\cdots a_{n+1}^n.
\]
The words $A$ and $B$ have length $15$, and after a renaming of letters we have to show that $f(Ac) < f(Bc)$. By Lemma~\ref{lem:lin} it is enough to show that $g_j(A) < g_j(B)$ for all $j \ge 1$. Let $h_m(w)$ be the sum in the definition of $g_m(w)$, restricted to nonempty factors $u_i$. Since $f(\emptyset) = 1$, we have
\[
g_j(w) = \sum_{m\ge0}\binom{j}{m}h_m(w),
\]
and $h_m(w) = 0$ for $m > |w|$. Lemma~\ref{lem:rec} gives the values of $f$ on all factors of $A$ and $B$, and from them we compute the following numbers. We have $h_0(A) = h_0(B) = 0$.
\[
\begin{array}{r|rr@{\qquad\qquad}r|rr@{\qquad\qquad}r|rr}
m & h_m(A) & h_m(B) & m & h_m(A) & h_m(B) & m & h_m(A) & h_m(B)\\\hline
1 & 13068 & 13838 & 6 & 26138 & 31228 & 11 & 1348 & 1429\\
2 & 23577 & 25638 & 7 & 19357 & 22937 & 12 & 418 & 431\\
3 & 30246 & 34263 & 8 & 12609 & 14647 & 13 & 95 & 96\\
4 & 32783 & 38433 & 9 & 7125 & 8048 & 14 & 14 & 14\\
5 & 31172 & 37142 & 10 & 3417 & 3739 & 15 & 1 & 1
\end{array}
\]
So $h_m(A) \le h_m(B)$ for all $m$, and $h_1(A) < h_1(B)$. Hence $g_j(A) < g_j(B)$ for all $j \ge 1$.
\end{proof}

\begin{remark}
We computed $f$ for all sorted words of length at most $21$. For the length $15$ the word $B$ is the only sorted word with the largest value. For the length $21$ the largest value is $2094682$, and it is attained only by $a_1a_2^2a_3^3a_4^3a_5^3a_6^4a_7^5$. We do not know the maximum over all words of these lengths.
\end{remark}

\section{Formalization in Lean~4}\label{sec:formal}
{\raggedright Theorems~\ref{thm:cons} and~\ref{thm:aba} and Corollary~\ref{cor:fib} are formalized in Lean~4 (v4.36.0)~\cite{lean} with Mathlib~\cite{mathlib}. The definitions of the maps and of the numbers of preimages, and the statements of the conjectures, come from the formalization of~\cite{gxy} in the repository \emph{formal-papers-2024}~\cite{fp}, where the conjectures are listed as open. The code is in the directory \path{stack-sorting-socks} of \url{https://github.com/wray-lee/oeis-conjectures-lean} at commit \texttt{b0304bdd85c41a0042d4aeafdedbf95a105230dd}. The main theorems are:\par}
{\footnotesize
\begin{verbatim}
theorem Sock.consAba_main {S F : PowerSeries Q} (h0 : constantCoeff S = 1)
    (h2 : S ^ 2 = 1 - 4 * X ^ 3) (hF : (1 - 2 * X + S) * F = 2 * X)
    {n : N} (hn : 1 <= n) :
    maxPreimages (stdMap phiConsAba) n <= coeff (n + 1) F /\
      (maxPreimages (stdMap phiConsAba) n = coeff (n + 1) F <-> n <= 11)
theorem Sock.maxPreimages_le_fib {n : N} (hn : 1 <= n) :
    maxPreimages (stdMap phiConsAba) n <= Nat.fib n
theorem Sock.not_consAba_conjecture : not MaxPreimagesConsAbaGFConjecture

theorem SockA.aba_main (m : N) :
    better m in standardizedSeqs ((m + 5) * (m + 5 + 1) / 2) /\
      #(preimageFinset (stdMap phiAba) (staircaseSeq (m + 5))) <
        #(preimageFinset (stdMap phiAba) (better m))
theorem SockA.staircase_lt_max {n : N} (hn : 5 <= n) :
    #(preimageFinset (stdMap phiAba) (staircaseSeq n)) <
      maxPreimages (stdMap phiAba) (n * (n + 1) / 2)
theorem SockA.not_staircase_conjecture : not MaxPreimagesAbaStaircaseConjecture
theorem SockA.values_fifteen :
    #(preimageFinset (stdMap phiAba) (staircaseSeq 5)) = 13068 /\
      #(preimageFinset (stdMap phiAba) (better 0)) = 13838
\end{verbatim}
}
(ASCII notation is used above for readability; the Lean source uses Unicode symbols. Casts to $\mathbb{Q}$ and the prefix \texttt{PowerSeries} are omitted.) Here \texttt{better m} is the word of Theorem~\ref{thm:aba} for $n = m+5$, and \texttt{staircaseSeq n} is $a_1a_2^2\cdots a_n^n$. The formal proof follows the text above. The finite computations, that is, the numbers of preimages for $n \le 11$ and the table of the $h_m$, are checked by the Lean kernel. The file \path{Proofs/Check/SkCheck.lean} runs \texttt{\#print axioms} on these seven theorems and outputs only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, no \texttt{native\_decide}, and no additional axiom.

The results that we state as computations are not formalized. These are the truth of Conjecture~6.2 for $n \le 4$, the check of Conjecture~6.3 for $n \le 13$, and the data in the two remarks.

We searched for earlier results on 27 December 2026 on arXiv, Zenodo, and GitHub, with a web search, and in the works that cite~\cite{gxy} according to OpenAlex and Semantic Scholar. We found no earlier solution of the two conjectures.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic, and Gemini, Google; Version~1 was reviewed with Gemini) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}